\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=.97in,bottom=1in,headsep=.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},pdftitle={A strict pentagon inequality in CAT(0) spaces}]{hyperref}
\allowdisplaybreaks[2]
\begin{document}
\title{A strict pentagon inequality in CAT(0) spaces}
\author{Josh Winters}
\date{19 December 2026}
\begin{abstract}
Consider five points in a CAT(0) space, divided into a triple and a pair.
If the sum of distances within the two groups exceeds the sum of distances
between them, we bound this excess strictly in terms of the tripod lengths
of the triple and the distances to the pair. The proof uses comparison
paths through the segment joining the pair and an exact polynomial
certificate on 26 cells. We give all interpolation weights needed to reproduce
the check.
\end{abstract}
\maketitle

\section{The inequality}
Take five sites $1,2,3,a,b$ of a CAT(0) space with distances $D$.
Let $d=D_{ab}$ and use $i,j,k$ for distinct indices in the
positive triple $\{1,2,3\}$. Put
\[
 A_i=D_{ia},\qquad B_i=D_{ib},\qquad
 e=d+\sum_{i<j}D_{ij}-\sum_i(A_i+B_i).
\]
Assume $e>0$. Determine $r_i$ from $D_{jk}=r_j+r_k$, and put
$s_i=(A_j+B_j+A_k+B_k)/2-D_{jk}$. Then $r_i>0$ and
\[
 \boxed{\quad \tau=\frac{2-\sum_i s_i/r_i}{\sum_i1/r_i}>e .\quad}   \tag{1}
\]
Equivalently, $\sum_i(s_i+e)/r_i<2$.
The proof uses the three comparison paths along $[a,b]$ and the
triangle inequalities.
\section{Cubic reduction and geometric estimates}

By triangles $s_i\ge0$ and $e=d-\sum s_i$, so scale to $d=1$.
Set
\[
 \begin{gathered}
 x_i=(A_j+A_k-D_{jk})/2,\quad y_i=(B_j+B_k-D_{jk})/2,\quad
 s_i=x_i+y_i,\quad c=e/2,\quad S=\sum s_i=1-2c,\\
 t_i=(A_i+B_i-1)/2,\quad P_i=t_jt_k,\quad T=t_1t_2t_3,\qquad
 m_i=(x_j+y_k+c)(x_k+y_j+c)-x_i y_i .
 \end{gathered}
\]
Then $x_i,y_i,t_i\ge0$, $r_i=t_i+s_i+c>0$. Direct expansion gives
\[
\begin{aligned}
 R&=2\prod_i r_i-\sum_i(s_i+2c)r_jr_k\\
  &=2T+\sum_i s_i(P_i-m_i)-c\sum_i(1-s_i)t_i\\
  &\qquad+2(\prod_i x_i+\prod_i y_i)
           +\sum_i(S-2s_i)x_i y_i-2c^2 .
\end{aligned}                                                       \tag{2}
\]
We prove $R>0$.

For each positive site lay its comparison triangle on $ab$ on a
separate Euclidean page. CAT comparison bounds the actual positive
pair distances above by the minimum route through the common base.
By the common-segment inequality (A1) in Appendix~\ref{sec:odd}, first with all $z_i=1/3$
and then with $z_i=0$, $z_j:z_k=\sqrt{t_k}:\sqrt{t_j}$,
\[
                     \sum_i t_i\ge12c,\qquad P_i\ge4c^2.             \tag{3}
\]
Indeed the perimeter is $2+2\sum t_i+2c$. All $t_i$ are positive
since otherwise taking the parameter of a zero entry to one would
give $2c\le0$. For the second choice the cost of the two nonzero
parameters is $\sqrt{P_i}$.

The pair comparison in Appendix~\ref{sec:pair} gives
$s_i>0$ and
\[
 P_i\ge m_i,\quad P_i\ge\omega_i(1+t_j+t_k),\qquad
 \omega_i=\frac{(m_i)_+^2}
 {(\sqrt{x_i(y_i+m_i)}+\sqrt{y_i(x_i+m_i)})^2}.                     \tag{4}
\]
That comparison includes crossings outside the common segment.
Since all $s_i$ are positive, $0<c<1/2$. For $m_i\le0$ the
expression for $\omega_i$ is taken to be zero.
\section{The polynomial certificate}

Write $h_i=x_i y_i/s_i$, so $0\le h_i\le s_i/4$, $H=\sum h_i$.
The following two estimates are useful for all $0\le v\le1$.
\[
 \begin{aligned}
 m_i &\ge M_i:=c(1-s_i-c)+(S-s_i)H-S h_i,\\
 s_i\omega_i&\ge (v-v^2/2)m_i-v^2 h_i .
 \end{aligned}                                                       \tag{5}
\]
The first remainder is $s_js_k(x_j/s_j-y_k/s_k)^2$.
For positive $m_i$ the square of the sum in (4) is at most
$4x_i y_i+2s_i m_i$. This reduces the second inequality to
$(m_i-v(m_i+2h_i))^2\ge0$. It holds directly otherwise.

Let $s_i\le p<1$. If $m_i>0$, substitution in (4) gives
$m_i=s_i\omega_i+2\sqrt{x_i y_i\omega_i(1+\omega_i)}$.
If $m_i\le0$ the same right side is an upper bound. Multiplying by $p$ and applying Young gives
$p m_i\le s_i\omega_i(1+(1-p)\omega_i)+p^2h_i/(1-p)$.
Since $u_i=t_j+t_k$ satisfies $\omega_i\le u_i/4$ by (4) and
AM--GM, we get
\[
 s_i(P_i-m_i)\ge (p-s_i) M_i-\frac{p^2}{1-p}h_i
   +\frac{3+p}{4}\left[(v-v^2/2)M_i-v^2 h_i\right]u_i .           \tag{6}
\]
Here $p-s_i\ge0$ matters when replacing $m_i$ by $M_i$.
One also has $s_i(P_i-m_i)\ge0$. Finally $T\ge M_i t_i$,
$T\ge4c^2t_i$ and $T\ge0$.

Choose nonnegative weights $\alpha_i,\beta_i,f_{ipv}$ with
$\sum_i(\alpha_i+\beta_i)\le2$ and $\sum_{p,v} f_{ipv}\le1$
for every $i$, with $p,v$ as in (6). Define
\[
 \begin{aligned}
 C={}&-2c^2+\sum_i s_i(S-2s_i)h_i+
  \sum_{i,p,v} f_{ipv}\left[(p-s_i)M_i-\frac{p^2}{1-p}h_i\right],\\
 G_i={}&-c(1-s_i)+\alpha_i M_i+4c^2\beta_i\\
 &+\sum_{j\ne i}\sum_{p,v} f_{jpv}\frac{3+p}{4}
                    \left[(v-v^2/2)M_j-v^2 h_j\right].
 \end{aligned}
\]
Apply these weights in (2) and discard the two nonnegative
products. Then $R\ge C+\sum_i G_i t_i$. By (3) it suffices to show
\[
                   G_i\ge0,\qquad C+12c G_i>0\quad(i=1,2,3).       \tag{7}
\]
Indeed use an index minimizing $G_i$. Both tests are affine in
the three $h_i$ jointly at fixed weights. Thus we only check the
eight corners $h_i\in\{0,s_i/4\}$, using weights depending on
the normalized slacks and $c$ alone. This step removes all three
differences $A_i-B_i$.
\section{Verification on a triangular prism}

Order the $s_i$ decreasingly and write $a_i=s_i/S$.
Then $a$ lies in the triangle with ordered vertices
$(1,0,0),(1/2,1/2,0),(1/3,1/3,1/3)$.
The data in Appendix~\ref{sec:weights} give
22 subtriangles over $0\le c\le1/7$ and four over
$1/7\le c\le1/2$. Each line starts with L or H for the
lower or higher interval, followed by a path of digits.
For vertices $a,b,d$ write $x,y,z$ for the midpoints opposite
them. The four children in order from digit zero are
$(a,z,y),(b,x,z),(d,y,x),(x,y,z)$. The paths are prefix free
and the area fractions $4^{-\mathrm{length}}$ sum to one on
each interval, proving coverage.

On each resulting cell interpolate all weights by the product of
the barycentric coordinates on the triangle and the interval.
The six nodes are the three ordered triangle vertices at the
low endpoint, then those at the high endpoint. A record
$k/i/P/V/F$ uses zero-based node and site indices. Its weight
at that node is $F/10^6$. It adds to $\alpha_i$ for
$(P,V)=(0,0)$, to $\beta_i$ for $(0,1)$, and otherwise to
$f_{ipv}$ for $p=P/1000,v=V/1000$. The budget inequalities
are checked at nodes and extend by interpolation. The lower
bound for $p$ uses the maximum of $s_i$ over the whole cell,
attained at a triangle vertex at the lower endpoint.

For the coefficient check, use
homogeneous variables $(A,B,C)$ for the triangle and $(U,V)$
for the interval, each group nonnegative and of positive sum.
In the code, $d$ is a common denominator for $s_i,c$ and
unit is the analogous weight denominator. Both are positive
integer multiples of $(A+B+C)(U+V)$. Each of the following
homogeneous polynomials of bidegree $(4,4)$ has 75 possible
coefficients.
\[
 4d^2\,\mathrm{unit}\,(A+B+C)(U+V)G_i,\qquad
 4d^3\,\mathrm{unit}\,(C+12cG_i).
\]
Here $C$ in the last expression denotes the constant term in
the bound for $R$. To compute the coefficients, substitute
\[
 c=\frac{c_0U+c_1V}{U+V},\qquad
 a_i=\frac{a_i^{(0)}A+a_i^{(1)}B+a_i^{(2)}C}{A+B+C},
 \qquad s_i=(1-2c)a_i,\qquad h_i=\epsilon_i s_i/4
\]
at each corner $\epsilon\in\{0,1\}^3$. Here $c_0,c_1$ are the
endpoints of the cell interval and the $a^{(j)}$ are its three
triangle vertices in the specified order. Clear common rational
denominators by positive integers. The additional factors denoted
by $d$ and $\mathrm{unit}$ above can be any positive multiples of
$(A+B+C)(U+V)$ that clear the slack and weight denominators.
Of $26\cdot8\cdot6\cdot75=93600$
coefficients, 2193 vanish and 91407 are positive. For the second
polynomial the coefficient of $z^4 x^4$ is strictly positive
for every $z\in\{A,B,C\}$ and $x=V$ on the low interval,
$x\in\{U,V\}$ on the high interval. At $c>0$ at least one such
monomial is positive. This proves (7), hence (1).

\section{Context}
Toyoda's characterization of CAT(0) distance tables on at most five
points uses weighted quadruple inequalities \cite{Toyoda}. Here we
extract a scalar quantitative consequence for an individual \(3+2\)
partition. The assumption \(e>0\) concerns the signed pentagonal form.
The conclusion controls the size of that form in terms of the same five
points. This type of bound is motivated by attempts to sharpen geometric
upper bounds for weighted graph tensors \cite[Problem~8.2]{Zhou}.
The inequality in this paper concerns metric geometry.

Whetstone \cite[Theorem~B1]{Whetstone} gives a sharp family of
five-point bounds for the same partition. If $P$ is the total
distance inside the triple and $C$ the total cross distance, that
family states $C\ge\alpha d+\sqrt{1-\alpha^2/9}\,P$ for
$0\le\alpha\le1$. Our bound (1) uses the individual lengths
$s_i$ and $r_i$.

For a comparison, take a five-point metric with every distance inside
the triple equal to $3/2$, the distance inside the pair equal to $1$,
and every cross distance equal to $437/500$. The triangle inequalities
hold. The Ptolemy inequalities hold since the only nontrivial check
is $3/2\le2(437/500)^2$. On this split, the right side of Whetstone's
bound is increasing on $[0,1]$ and has maximum $1+3\sqrt2<1311/250=C$.
On every other split, $C\ge d+P$. Thus the table passes the entire family
on all splits. On the displayed split it has $e=64/250$ and
$\tau=63/250$, so (1) excludes it.

\appendix
\section{Proof of the common-segment bound}\label{sec:odd}
We give the argument for any odd cycle of $n\ge3$ tips. Let
$d_{i,i+1}$ be bounded by the shortest route from the comparison
tip $i$ to the comparison tip $i+1$ through their common unit segment.
Write $r_i$ for half the excess of the two anchor distances over one.
For $0\le z_i<1$ and $\sum_i z_i\ge1$ we prove
\[
 \sum_{i=1}^n d_{i,i+1}
 \le n-1+\sum_{i=1}^n\left(2+\frac{z_i^2}{1-z_i}\right)r_i .
 \tag{A1}
\]
Indices are cyclic.
\subsection{An inequality for two directions}

Work with $0<z<1$, $h=1-z$, $g=z^2/(1-z)$,
$C=2+g=h+1/h$. Take horizontal direction components $x,y\in[-1,1]$
and set
\[
 A_0=x+y,\quad B_0=\sqrt{1-x^2}+\sqrt{1-y^2},\quad
 S^2=A_0^2+B_0^2 .
\]
Define
\[
 \begin{aligned}
 M &= \sup_{R\ge1}\left[
        \sqrt{A_0^2R^2+B_0^2(R^2-1)} - C(R-1)\right],\\
 D &= 2-M,\qquad
 (a,b,c,d)=\tfrac14(2-D+x+y,\ D+x-y,\ D-x+y,\ 2-D-x-y).
 \end{aligned}                                                     \tag{A2}
\]
The four entries sum to one. They are nonnegative and satisfy
\[
             \boxed{\qquad z\sqrt{ad}\le(1-z)\sqrt{bc}.\qquad}       \tag{A3}
\]
For $z=0$ we can use $D=|x-y|$ in (A2)--(A3).

First take $|x|,|y|<1$. The value at $R=1$ gives $M\ge |x+y|$.
For the opposite bound use $C\ge2$ and maximize with $C=2$.
The derivative of the square root in (A2) is
$S^2 R/\sqrt{S^2R^2-B_0^2}$ on $R>1$, decreasing to $S$.
If $C|A_0|\ge S^2$ the maximum is at $R=1$. Otherwise for $C>S$
the stationary value gives
\[
                        M=C-(B_0/S)\sqrt{C^2-S^2}.                 \tag{A4}
\]
This expression also gives the supremum by a limit if $C=S=2$.
For $C=2$ it applies because
$S^2\ge2|A_0|$, with strict inequality for interior directions,
as seen by writing $x=\sin\alpha,\ y=\sin\beta$ with angles
between $-\pi/2$ and $\pi/2$. Indeed
$S=2\cos((\alpha-\beta)/2)$, $B_0/S=\cos((\alpha+\beta)/2)$.
Thus the value for $C=2$ is $2-|x-y|$. This proves
$|x-y|\le D\le2-|x+y|$, which gives nonnegativity.

If $M=|x+y|$ then $ad=0$ and (A3) holds. Otherwise apply (A4).
Use the abbreviations
\[
 \begin{gathered}
  k=\sqrt{ad},\qquad e=\sqrt{bc},\qquad \lambda=k^2-e^2,\\
  P=\sqrt{(a+b)(b+d)},\qquad Q=\sqrt{(a+c)(c+d)},\qquad
  T=P+Q,\qquad L=PQ+\lambda .
 \end{gathered}
\]
Here $P=\sqrt{(1+x)(1-y)}/2$ and $Q=\sqrt{(1-x)(1+y)}/2$.
Thus $T=B_0/S$ and $S^2=4(1-(P-Q)^2)$ by the same angle formulas.
Also $P^2=b+\lambda$, $Q^2=c+\lambda$. Consequently
\[
   T^2=b+c+2L,\qquad T^2(P-Q)^2=(b-c)^2,\qquad
   L^2-(1-T^2)e^2=T^2k^2 .
\]
The last equality follows from
$L^2-\lambda T^2=(P^2-\lambda)(Q^2-\lambda)=bc$.

Squaring (A4), i.e. $(C-M)^2=T^2(C^2-S^2)$, and substituting
$C=2+g,\ M=2-2(b+c)$ yields
\[
             (1-T^2)g^2-8Lg+16e^2=0.
\]
We have $(1-T^2)g\le4L$. Indeed this is equivalent to
$(1-T^2)C\le M$, and
$(1-T^2)C=A_0^2 C/S^2\le|A_0|\le M$
by the stationary regime. Thus
$4L-(1-T^2)g=4Tk$ by the square identity above, and
\[
                            g(L+Tk)=4e^2 .                          \tag{A5}
\]
This argument also applies at $T=1$.

Finally $P\ge k+b$ since $P^2-(k+b)^2=b(a+d-2k)\ge0$,
and $Q\ge k+c$ likewise. Therefore
\[
                 L+Tk=(P+k)(Q+k)-e^2\ge4k(k+e).
\]
If $k>0$, (A5) gives $g\le e^2/(k(k+e))$. The right side is
the value of the increasing function $s^2/(1-s)$ at $s=e/(e+k)$,
which proves (A3). At $k=0$ it is immediate. These local bounds
extend to boundary directions by continuity. For $C>2$ the
supremum is over a uniformly bounded interval since $S\le2$,
and for $C=2$ the stated upper bound on the expression at each
finite $R$ passes to the limit.

\subsection{Adding along a path with opposite endpoint values}

Let $x_0,\ldots,x_N\in[-1,1]$ with $x_N=-x_0$. On each step
$i$ take $x=x_{i-1},y=x_i$ in (A2) and use the local bound
(A3) with parameter $z_i$. Steps with $z_i=0$ and
$D_i=|x_{i-1}-x_i|$ are allowed. We claim
\[
              \sum_i z_i\ge1\quad\Longrightarrow\quad
                              \sum_i D_i\ge2 .                     \tag{A6}
\]
Suppose $\epsilon=(2-\sum D_i)/4>0$. The four entries of (A2)
on each step satisfy
\[
   a_i=\epsilon+\sum_{j<i}c_j+\sum_{j>i} b_j,\qquad
   d_i=\epsilon+\sum_{j<i}b_j+\sum_{j>i} c_j.
\]
These are telescoping sums using $x_N=-x_0$. Cauchy--Schwarz
gives
\[
                  \sqrt{a_i d_i}\ge\epsilon+\sum_{j\ne i}\sqrt{b_jc_j}.
\]
By (A3) this implies
\[
                 z_i\le\frac{\sqrt{b_i c_i}}
                                   {\epsilon+\sum_j\sqrt{b_jc_j}} .
\]
Summing contradicts $\sum z_i\ge1$. This proves (A6).

\subsection{Supporting directions for the distances}

Use centered coordinates in twice the original length units, so
the anchor positions are $-1,1$. Let $(X_i,Y_i)$ be tip coordinates
with heights taken nonnegative. Set $R_i=1+2r_i$. The ellipse of
fixed sum of distances to the two endpoints has semiaxes
$R_i,\sqrt{R_i^2-1}$. For example at original bias
$t_i=(1+d_{Ai}-d_{Bi})/2$ one has
\[
         X_i=R_i(2t_i-1),\qquad
         Y_i=2\sqrt{R_i^2-1}\sqrt{t_i(1-t_i)} .
\]
For each cycle edge $ij$ bound its distance by the shortest route
via a point of the anchor segment. This is equality for separate
pages. There are unit directions with horizontal components
$v_{ij},v_{ji}\in[-1,1]$, vertical components
$w_{ij}=\sqrt{1-v_{ij}^2}, w_{ji}=\sqrt{1-v_{ji}^2}$, giving
\[
  2d_{ij}\le X_i v_{ij}+Y_i w_{ij}+X_j v_{ji}+Y_j w_{ji}
                                                -|v_{ij}+v_{ji}| .
\]
Indeed for positive heights choose unit vectors from the minimizing
crossing coordinate $s\in[-1,1]$ to each tip. The derivative of
the broken length in the crossing coordinate is $-v_{ij}-v_{ji}$.
Thus $s(v_{ij}+v_{ji})=|v_{ij}+v_{ji}|$, also when the minimum
occurs at an endpoint. Zero heights follow by continuity.

At each tip use (A2) with its two horizontal components in
cyclic order. The two dot products there sum to at most
$M_i+C_i(R_i-1)$ by the ellipse support function.
We are free to negate both horizontal components in (A2)
since that does not change $D_i$. Traverse the cycle, using
alternating signs at successive tips. Insert a step with
parameter zero between the outgoing component at each tip
and the incoming one at the next. The two signs are opposite,
so the cost $D$ of this inserted step is $|v_{ij}+v_{ji}|$.
After traversing an odd number of tips the final incoming
component has the opposite sign from the initial one.

Thus by (A6) the sum of all local deficits $D_i$ and all edge
penalties is at least two. The sum of the upper bounds on twice
the distances is at most
$2n-2+\sum_i C_i(R_i-1)$. Dividing by two proves (A1).

\section{Proof of the pair comparison}\label{sec:pair}
This section assumes only $c>0$. Fix $i$, with the remaining
indices $j,k$. Use the local variables
\[
 \begin{gathered}
 P=t_j,\quad T=t_k,\quad X=x_i,\quad Y=y_i,\quad
 Z=x_j+y_k+c,\quad W=x_k+y_j+c,\quad H=1+P+T,\\
 m_i=ZW-XY,\qquad K=X+m_i,\qquad J=Y+m_i .
 \end{gathered}
\]
Since $X+Y+Z+W=1$, we have
\[
 \begin{aligned}
 A_j&=P+X+W,& A_k&=T+X+Z,& K&=(X+W)(X+Z),\\
 B_j&=P+Y+Z,& B_k&=T+Y+W,& J&=(Y+Z)(Y+W).
 \end{aligned}
\]
Here $D_{jk}=H-X-Y$, and $Z,W,P,T>0$, so both
comparison triangles are nondegenerate.

We claim that the upper bound on $D_{jk}$ via the shortest
comparison path through $[a,b]$ is equivalent to
\[
 H\sqrt K\le
 \sqrt{X(H-Y)(H+PT)}+\sqrt{Y(H-X)PT}.                             \tag{B6}
\]
One may first swap $a,b$ to ensure $X\le Y$. In fact the squared
form (B8) below will be symmetric, so (B6) applies in either order.

Let $\alpha_j,\alpha_k$ be the angles at $a$ in the comparison
triangles. By the half-angle formulas,
\[
 A_j\cos^2(\alpha_j/2)=(1+P)(X+W),\qquad
 A_j\sin^2(\alpha_j/2)=P(Y+Z).
\]
Hence the cosine of the half-sum of the two angles multiplied
by $\sqrt{A_j A_k}$ is
$\phi=\sqrt{K(H+PT)}-\sqrt{JPT}$. At $b$ the corresponding
quantity is $\psi=\sqrt{J(H+PT)}-\sqrt{KPT}>0$ since $J\ge K$.

Unfold the two tips to opposite sides of the base. The crossing
point of their straight segment with the base line is at or beyond
$a$ away from $b$ exactly when $\alpha_j+\alpha_k\ge\pi$.
Indeed its signed coordinate from $a$ toward $b$ has the sign
of $\cot\alpha_j+\cot\alpha_k$ by linear interpolation of the
heights. The analogous condition at $b$ is excluded by $\psi>0$.
If $\phi\le0$ the shortest route through the base segment
goes through $a$ by convexity of the broken length, and
$D_{jk}\le A_j+A_k$ already holds. If $\phi>0$ the shortest
route is straight. Its squared length is
$(A_j+A_k)^2-4\phi^2$. Thus in both cases the comparison is
equivalent to
\[
         \phi\le\tfrac12\sqrt{(A_j+A_k)^2-D_{jk}^2}
                    =\sqrt{X(H-Y)}.                              \tag{B7}
\]
In particular the clipped case requires no squaring of a negative
cosine. With $J=K+Y-X$ the left side is strictly increasing in
$K>0$ by differentiation. At equality we would have
$\psi=\sqrt{Y(H-X)}$ by $\psi^2-\phi^2=H(Y-X)$.
Inverting the two linear equations for $\sqrt K,\sqrt J$
gives exactly (B6), with equality in (B6) yielding (B7) at equality
by substitution. The case $X=Y=0$ is impossible because then
$K=J>0$ and (B7) fails.

Squaring (B6), substituting $K=X+ZW-XY$, and using
$H+PT=(H-P)(H-T)$ gives
\[
 \begin{aligned}
 H^2 ZW\le{}& XY(H-1)H+PT[(X+Y)H-2XY]\\
 &+2\sqrt{PTXY(H-P)(H-T)(H-X)(H-Y)} .
 \end{aligned}                                                    \tag{B8}
\]
Equivalently, the following squared correction to Ptolemy holds.
\[
 PT+XY-ZW\ \ge\
 \frac{\big(\sqrt{PT(H-X)(H-Y)}-\sqrt{XY(H-P)(H-T)}\big)^2}{H^2}.
                                                                      \tag{B9}
\]
Indeed $A_jB_k+A_kB_j-D_{jk}=2(PT+XY-ZW)$.
The right side of (B8) divided by $H^4$ is
$\sigma_3-2\sigma_4+2\sqrt{\sigma_4\prod_\ell(1-d_\ell)}$
for the elementary symmetric functions of $d=(P,T,X,Y)/H$.

The right side of (B9) is nonnegative, giving $PT\ge m_i$.
In particular $X+Y>0$, as shown above.
For the other bound put $\rho=\sqrt{PT/(H+PT)}$.
Dropping factors $\sqrt{1-Y/H},\sqrt{1-X/H}$ in (B6) gives
\[
 K(1-\rho^2)\le(\sqrt X+\rho\sqrt Y)^2.
\]
Thus $(m_i+X+Y)\rho^2+2\sqrt{XY}\rho\ge m_i$.
If $m_i>0$, solving the quadratic yields
$\rho\ge m_i/(\sqrt{XY}+\sqrt{KJ})$. The identity
\[
   (\sqrt{XY}+\sqrt{KJ})^2-m_i^2=(\sqrt{XJ}+\sqrt{YK})^2
\]
then gives $PT/H=\rho^2/(1-\rho^2)\ge\omega_i$.
For $m_i\le0$ the bound follows from $\omega_i=0$.

\section{Certificate data}\label{sec:weights}
Each cell key appears on a separate line. The following records,
up to the next key, are the node weights of that cell. All records
are integers in the format specified in Section~4.

{\fontsize{8}{10}\selectfont
\begin{verbatim}
L00
0/1/500/500/1000000 0/2/500/500/1000000 0/1/0/0/672556 0/2/0/0/672294 1/1/0/0/643305
1/1/450/500/304027 1/1/500/500/348140 1/1/500/750/268058 1/2/0/0/718018
1/2/400/500/375955 1/2/400/750/342598 1/2/450/500/178328 2/1/0/0/696047
2/1/450/500/520037 2/1/450/750/294697 2/2/0/0/712755 2/2/400/500/339775
2/2/400/750/164626 2/2/450/500/403741 3/1/0/0/833216 3/2/0/0/1166783 3/2/675/750/775297
4/1/0/0/814440 4/1/675/750/268433 4/2/0/0/1064451 4/2/675/750/775503 5/1/0/0/816746
5/1/675/750/437831 5/2/0/0/994630 5/2/675/750/841667

L01
0/1/0/0/667482 0/1/500/500/301776 0/1/500/750/213100 0/1/550/500/117009 0/2/0/0/834701
0/2/300/500/699401 0/2/360/500/117723 1/0/0/0/3139 1/1/0/0/763687 1/1/450/500/328917
1/1/500/500/195575 1/1/500/750/65397 1/2/0/0/829634 1/2/360/500/36437 1/2/400/500/609098
2/1/0/0/628421 2/1/500/500/353520 2/1/500/750/28550 2/1/550/750/374230 2/2/0/0/753338
2/2/360/500/113497 2/2/360/750/91919 2/2/400/500/794583 3/1/0/0/670537
3/1/675/750/328968 3/2/0/0/1056227 3/2/675/750/1000000 4/0/0/0/76110 4/1/0/0/736695
4/1/675/750/564618 4/2/0/0/968449 4/2/675/750/1000000 5/1/0/0/705639 5/1/675/750/17832
5/2/0/0/1159903 5/2/675/750/1000000

L02
0/0/0/0/258199 0/1/0/0/818638 0/1/450/500/155665 0/1/450/750/224756 0/1/500/750/92711
0/2/0/0/820857 0/2/450/500/294123 0/2/450/750/214869 1/1/0/0/716929 1/1/450/500/308510
1/1/450/750/181981 1/1/500/500/287126 1/2/0/0/734249 1/2/450/500/716126
1/2/450/750/127501 2/0/0/0/15434 2/1/0/0/777401 2/1/450/500/112074 2/1/450/750/65953
2/1/500/500/392963 2/2/0/0/839569 2/2/400/500/556328 2/2/400/750/41347 3/0/0/0/284733
3/1/0/0/819975 3/1/600/750/718659 3/2/0/0/895290 3/2/600/750/724105 3/2/675/750/163435
4/1/0/0/772636 4/1/675/750/368509 4/2/0/0/1020518 4/2/675/750/946346 5/0/0/0/226579
5/1/0/0/796022 5/1/675/750/531583 5/2/0/0/977398 5/2/675/750/838102

L03
0/1/0/0/763361 0/1/450/500/389069 0/1/450/750/37990 0/1/500/500/180707 0/2/0/0/828193
0/2/360/500/305980 0/2/400/500/339048 1/1/0/0/698542 1/1/450/750/312 1/1/500/500/295706
1/1/500/750/385763 1/2/0/0/748463 1/2/400/500/368611 1/2/400/750/31751
1/2/450/500/532579 2/1/0/0/631646 2/1/500/750/401244 2/1/550/500/338467
2/1/550/750/18394 2/2/0/0/750837 2/2/400/500/863514 2/2/400/750/124172 3/0/0/0/94089
3/1/0/0/736579 3/1/675/750/521752 3/2/0/0/979675 3/2/675/750/1000000 4/1/0/0/788787
4/1/675/750/395151 4/2/0/0/1014387 4/2/675/750/906588 5/1/0/0/765401 5/1/675/750/159623
5/2/0/0/1106857 5/2/675/750/875239

L100
0/0/0/0/500236 0/0/675/750/40224 0/1/0/0/499931 0/1/675/750/29055 0/2/0/0/985626
0/2/80/500/244641 0/2/80/750/480059 1/0/0/0/528679 1/0/675/750/106710 1/1/0/0/511456
1/1/675/750/71693 1/2/0/0/959864 1/2/225/500/196244 1/2/225/750/510348 1/2/300/500/33689
2/0/0/0/428036 2/0/675/750/771 2/1/0/0/562586 2/1/675/750/49115 2/2/0/0/989692
2/2/80/500/645610 2/2/80/750/167247 3/0/0/0/380218 3/1/0/0/549614 3/1/675/750/391124
3/2/0/0/1070166 3/2/675/750/1000000 4/0/0/0/371097 4/0/675/750/10910 4/1/0/0/611903
4/1/675/750/572466 4/2/0/0/1016999 4/2/675/750/1000000 5/0/0/0/337005 5/1/0/0/584993
5/1/675/750/324436 5/2/0/0/1078000 5/2/675/750/1000000

L101
0/0/0/0/530181 0/0/600/750/22955 0/0/675/750/112235 0/1/0/0/551784 0/1/600/750/197353
0/2/0/0/918033 0/2/225/750/112046 0/2/300/500/131046 0/2/300/750/487770 1/0/0/0/471533
1/0/675/750/59216 1/1/0/0/572068 1/1/675/750/124325 1/2/0/0/956397 1/2/225/500/379616
1/2/225/750/276416 1/2/300/750/75257 2/0/0/0/523097 2/0/675/750/101304 2/1/0/0/520868
2/1/600/750/93101 2/2/0/0/956034 2/2/225/500/214927 2/2/225/750/518294 3/0/0/0/398262
3/0/675/750/99459 3/1/0/0/639809 3/1/550/750/406874 3/1/600/750/279068 3/2/0/0/961928
3/2/600/750/397487 3/2/675/750/602512 4/0/0/0/328507 4/1/0/0/644115 4/1/675/750/500573
4/2/0/0/1027377 4/2/675/750/1000000 5/0/0/0/365370 5/0/675/750/152 5/1/0/0/617245
5/1/600/750/3540 5/1/675/750/578328 5/2/0/0/1017384 5/2/675/750/1000000

L102
0/0/0/0/319201 0/1/0/0/625087 0/1/675/750/146550 0/2/0/0/960892 0/2/150/500/659262
0/2/225/500/133447 1/0/0/0/385104 1/1/0/0/562450 1/1/675/750/93320 1/2/0/0/978209
1/2/80/500/406939 1/2/80/750/125025 1/2/150/500/289540 2/0/0/0/433592 2/1/0/0/583337
2/1/600/750/105870 2/1/675/750/55385 2/2/0/0/958633 2/2/225/500/496990
2/2/225/750/250626 2/2/300/750/22772 3/0/0/0/292472 3/1/0/0/616353 3/1/675/750/255367
3/2/0/0/1091173 3/2/675/750/1000000 4/0/0/0/335172 4/1/0/0/586378 4/1/675/750/328372
4/2/0/0/1078448 4/2/675/750/1000000 5/0/0/0/328825 5/1/0/0/643536 5/1/675/750/500162
5/2/0/0/1027637 5/2/675/750/1000000

L103
0/0/0/0/458038 0/0/675/750/27759 0/1/0/0/583087 0/1/600/750/43400 0/1/675/750/95067
0/2/0/0/958873 0/2/225/500/332528 0/2/225/750/337375 0/2/300/500/65864 1/0/0/0/425400
1/0/675/750/132 1/1/0/0/562609 1/1/675/750/43229 1/2/0/0/990681 1/2/80/500/644869
1/2/80/750/166106 2/0/0/0/501129 2/0/675/750/41854 2/1/0/0/540522 2/1/600/750/139901
2/2/0/0/958347 2/2/150/750/79834 2/2/225/500/231076 2/2/225/750/431783 3/0/0/0/327658
3/1/0/0/644699 3/1/675/750/500150 3/2/0/0/1027641 3/2/675/750/1000000 4/0/0/0/336286
4/1/0/0/585240 4/1/675/750/328285 4/2/0/0/1078472 4/2/675/750/1000000 5/0/0/0/366491
5/1/0/0/616140 5/1/600/750/381768 5/1/675/750/205908 5/2/0/0/1017368 5/2/675/750/1000000

L11
0/0/0/0/414036 0/0/600/750/201485 0/1/0/0/491632 0/1/500/750/374187 0/2/0/0/834518
0/2/300/500/489701 0/2/300/750/273466 0/2/360/500/151749 1/0/0/0/419214
1/0/600/750/93508 1/1/0/0/667410 1/1/600/750/239601 1/1/675/750/8321 1/2/0/0/913374
1/2/300/500/100901 1/2/300/750/357080 1/2/360/500/185257 2/0/0/0/533936
2/0/600/750/156814 2/0/675/750/15087 2/1/0/0/540551 2/1/550/750/106272 2/1/600/750/99354
2/2/0/0/913379 2/2/300/750/619398 3/0/0/0/536745 3/0/675/750/434349 3/1/0/0/630276
3/1/550/750/490487 3/1/600/750/212636 3/2/0/0/832977 3/2/550/500/130230
3/2/550/750/730706 3/2/600/500/51788 4/0/0/0/415899 4/0/675/750/377431 4/1/0/0/680474
4/1/600/750/473872 4/1/675/750/93174 4/2/0/0/903625 4/2/600/750/100883
4/2/675/750/706678 5/0/0/0/483785 5/0/675/750/342580 5/1/0/0/617433 5/1/550/750/479925
5/1/600/750/182063 5/2/0/0/898780 5/2/600/750/355005 5/2/675/750/486010

L12
0/0/0/0/125447 0/1/0/0/632344 0/1/550/500/9866 0/1/550/750/504333 0/2/0/0/841530
0/2/225/500/120292 0/2/300/500/774355 1/0/0/0/137887 1/1/0/0/625352 1/1/450/750/32832
1/1/500/750/376584 1/2/0/0/897796 1/2/150/500/707028 1/2/225/500/85793 2/0/0/0/273065
2/1/0/0/666406 2/1/500/750/439844 2/1/550/750/11743 2/2/0/0/865663 2/2/300/500/385726
2/2/300/750/193051 2/2/360/500/155184 3/1/0/0/667063 3/1/675/750/383216 3/2/0/0/1036128
3/2/675/750/1000000 4/0/0/0/156932 4/1/0/0/621592 4/1/675/750/472967 4/2/0/0/1027459
4/2/675/750/1000000 5/0/0/0/299509 5/1/0/0/712098 5/1/600/750/327652 5/1/675/750/256841
5/2/0/0/988392 5/2/675/750/1000000

L13
0/0/0/0/416525 0/0/675/750/26893 0/1/0/0/665423 0/1/550/750/9180 0/1/600/750/250029
0/2/0/0/918050 0/2/300/500/289467 0/2/300/750/317597 0/2/360/500/84890 1/0/0/0/343464
1/1/0/0/625072 1/1/675/750/145029 1/2/0/0/964577 1/2/150/500/612316 1/2/225/500/117408
1/2/225/750/48604 2/0/0/0/534220 2/0/675/750/122548 2/1/0/0/548772 2/1/550/750/142054
2/1/600/750/84474 2/2/0/0/917007 2/2/225/750/189256 2/2/300/500/299471
2/2/300/750/243378 3/0/0/0/288727 3/1/0/0/720003 3/1/600/750/453584 3/1/675/750/124031
3/2/0/0/991268 3/2/600/750/140343 3/2/675/750/859656 4/0/0/0/291876 4/1/0/0/617476
4/1/675/750/276179 4/2/0/0/1090646 4/2/675/750/1000000 5/0/0/0/400784 5/0/675/750/103206
5/1/0/0/641826 5/1/550/750/495893 5/1/600/750/197333 5/2/0/0/957388 5/2/600/750/530629
5/2/675/750/469370

L20
0/0/0/0/574140 0/0/500/750/297355 0/0/550/750/1371 0/1/0/0/665399 0/1/400/750/451279
0/1/450/750/93815 0/2/0/0/666279 0/2/400/750/396866 0/2/450/750/139553 1/0/0/0/443540
1/0/500/750/129058 1/0/550/750/107026 1/1/0/0/748706 1/1/450/750/438227
1/1/500/750/23261 1/2/0/0/750323 1/2/400/750/81136 1/2/450/750/400504 2/0/0/0/532045
2/0/500/750/85123 2/0/550/750/171792 2/1/0/0/626648 2/1/400/750/94869 2/1/450/750/390402
2/2/0/0/750326 2/2/360/750/100073 2/2/400/750/476557 3/0/0/0/652726 3/0/550/750/607045
3/1/0/0/663956 3/1/500/750/727423 3/2/0/0/683317 3/2/450/500/213772 3/2/450/750/164099
3/2/500/750/436196 4/0/0/0/575894 4/0/550/750/645261 4/1/0/0/681220 4/1/500/750/658199
4/2/0/0/742885 4/2/500/750/810397 5/0/0/0/617082 5/0/550/750/623392 5/1/0/0/637497
5/1/500/750/497947 5/1/550/750/176198 5/2/0/0/745420 5/2/450/500/84909
5/2/500/500/285872 5/2/500/750/441868

L21
0/0/0/0/319190 0/0/675/750/4383 0/1/0/0/831966 0/1/450/750/24790 0/1/500/750/388026
0/2/0/0/832116 0/2/450/750/155029 0/2/500/750/281842 1/0/0/0/360030 1/0/675/750/80803
1/1/0/0/708800 1/1/450/750/43597 1/1/500/750/396322 1/2/0/0/830531 1/2/360/750/159420
1/2/400/500/153451 1/2/400/750/304912 2/0/0/0/374689 2/0/675/750/75324 2/1/0/0/750042
2/1/400/750/303357 2/1/450/750/272393 2/2/0/0/752220 2/2/400/750/276497
2/2/450/750/292517 3/0/0/0/338929 3/0/675/750/218341 3/1/0/0/792750 3/1/550/750/668809
3/2/0/0/868319 3/2/550/750/230083 3/2/600/750/619943 4/0/0/0/420674 4/0/675/750/269494
4/1/0/0/722677 4/1/500/750/182158 4/1/550/750/542171 4/2/0/0/856647 4/2/550/500/409067
4/2/550/750/552624 5/0/0/0/467384 5/0/675/750/307474 5/1/0/0/740240 5/1/400/750/165805
5/1/450/750/641286 5/2/0/0/792375 5/2/450/750/548249 5/2/500/500/397348
5/2/500/750/54402

L220
0/0/0/0/464009 0/0/600/750/192177 0/1/0/0/542088 0/1/450/750/92784 0/1/500/750/293037
0/2/0/0/833456 0/2/300/750/132936 0/2/360/750/543271 1/0/0/0/469497 1/0/550/750/252390
1/1/0/0/536451 1/1/450/750/249954 1/1/500/750/169931 1/2/0/0/791603 1/2/360/750/692972
1/2/400/750/4425 2/0/0/0/430582 2/0/600/750/166301 2/1/0/0/648502 2/1/500/750/387921
2/1/550/750/2954 2/2/0/0/833512 2/2/360/750/359217 2/2/400/750/229890 3/0/0/0/586658
3/0/550/750/302810 3/0/600/750/287438 3/1/0/0/616184 3/1/500/750/419624
3/1/550/750/249374 3/2/0/0/797156 3/2/550/750/418495 3/2/600/500/73064
3/2/600/750/256628 4/0/0/0/598342 4/0/550/750/400786 4/0/600/750/189855 4/1/0/0/614356
4/1/500/750/227075 4/1/550/750/411718 4/2/0/0/787300 4/2/500/500/293133
4/2/500/750/121950 4/2/550/750/407322 5/0/0/0/557072 5/0/550/750/437136
5/0/600/750/174800 5/1/0/0/646291 5/1/500/750/522505 5/1/550/750/127180 5/2/0/0/796635
5/2/550/750/239120 5/2/600/500/54751 5/2/600/750/443068

L221
0/0/0/0/538343 0/0/500/750/78508 0/0/550/750/182197 0/1/0/0/623199 0/1/400/750/64494
0/1/450/750/415641 0/2/0/0/749996 0/2/400/750/563511 1/0/0/0/472342 1/0/550/750/228449
1/1/0/0/664187 1/1/450/750/180253 1/1/500/750/238643 1/2/0/0/791766 1/2/400/750/528710
1/2/450/750/22801 2/0/0/0/536297 2/0/550/750/246973 2/1/0/0/605353 2/1/450/750/275911
2/1/500/750/145247 2/2/0/0/791776 2/2/360/750/154929 2/2/400/750/409882 3/0/0/0/606271
3/0/550/750/394644 3/0/600/750/189684 3/1/0/0/619641 3/1/500/750/161441
3/1/550/750/462781 3/2/0/0/774086 3/2/450/750/208083 3/2/500/500/387052
3/2/500/750/287076 4/0/0/0/577149 4/0/550/750/550682 4/0/600/750/77387 4/1/0/0/640996
4/1/500/750/239090 4/1/550/750/380905 4/2/0/0/781853 4/2/500/500/141838
4/2/500/750/70495 4/2/550/750/587305 5/0/0/0/592015 5/0/550/750/301519
5/0/600/750/274543 5/1/0/0/620516 5/1/500/750/423057 5/1/550/750/231337 5/2/0/0/787468
5/2/500/750/496386 5/2/550/500/289889 5/2/550/750/33163

L222
0/0/0/0/414496 0/0/600/750/130323 0/1/0/0/707212 0/1/500/750/310094 0/1/550/750/80247
0/2/0/0/833440 0/2/400/750/508356 0/2/450/750/43083 1/0/0/0/432871 1/0/600/750/167949
1/1/0/0/647094 1/1/500/750/376155 1/1/550/750/13806 1/2/0/0/833060 1/2/360/750/293634
1/2/400/750/291702 2/0/0/0/400247 2/0/600/750/71065 2/0/675/750/64704 2/1/0/0/666699
2/1/450/750/433421 2/1/500/750/62778 2/2/0/0/791878 2/2/360/750/152064
2/2/400/750/455037 3/0/0/0/492852 3/0/600/750/496005 3/0/675/750/38636 3/1/0/0/681528
3/1/550/750/343701 3/1/600/750/265465 3/2/0/0/825618 3/2/550/500/60218 3/2/600/500/46841
3/2/600/750/698279 4/0/0/0/535029 4/0/600/750/549450 4/1/0/0/651213 4/1/500/750/42321
4/1/550/750/599456 4/2/0/0/813756 4/2/550/500/180664 4/2/550/750/171281
4/2/600/750/442728 5/0/0/0/543954 5/0/600/750/532688 5/1/0/0/661389 5/1/500/750/608015
5/1/550/750/59208 5/2/0/0/794656 5/2/500/500/244170 5/2/500/750/23316 5/2/550/750/576808

L223
0/0/0/0/400049 0/0/600/750/65885 0/0/675/750/67116 0/1/0/0/667794 0/1/450/750/457912
0/1/500/750/42470 0/2/0/0/791857 0/2/360/750/208053 0/2/400/750/402833 1/0/0/0/427698
1/0/600/750/146148 1/0/675/750/14228 1/1/0/0/645862 1/1/500/750/393376 1/1/550/750/1671
1/2/0/0/832978 1/2/360/750/285168 1/2/400/750/300885 2/0/0/0/456521 2/0/600/750/178910
2/0/675/750/1593 2/1/0/0/582100 2/1/400/750/40944 2/1/450/750/447822 2/2/0/0/791890
2/2/360/750/673080 3/0/0/0/565437 3/0/550/750/465748 3/0/600/750/136996 3/1/0/0/652670
3/1/500/750/647356 3/2/0/0/781891 3/2/500/500/121662 3/2/500/750/8246 3/2/550/750/658804
4/0/0/0/553195 4/0/550/750/369967 4/0/600/750/230337 4/1/0/0/649536 4/1/500/750/659259
4/2/0/0/797268 4/2/550/750/227473 4/2/600/500/54156 4/2/600/750/456196 5/0/0/0/590568
5/0/550/750/344585 5/0/600/750/227660 5/1/0/0/623722 5/1/500/750/667331 5/2/0/0/785709
5/2/500/500/44462 5/2/500/750/538581 5/2/550/500/233820

L23
0/0/0/0/394948 0/0/550/750/19306 0/0/600/750/119447 0/1/0/0/708368 0/1/500/750/397787
0/1/550/750/14173 0/2/0/0/829261 0/2/400/750/445387 0/2/450/750/94928 1/0/0/0/465309
1/0/550/750/69865 1/0/600/750/113403 1/1/0/0/622505 1/1/400/750/406202
1/1/450/750/151965 1/2/0/0/750374 1/2/360/750/619101 1/2/400/750/44770 2/0/0/0/378082
2/0/600/750/136490 2/0/675/750/11383 2/1/0/0/751454 2/1/400/750/85377 2/1/450/750/432467
2/2/0/0/751428 2/2/400/750/126313 2/2/450/750/399594 3/0/0/0/502488 3/0/600/750/545219
3/1/0/0/687738 3/1/500/750/661062 3/2/0/0/809772 3/2/550/750/496492 3/2/600/500/5239
3/2/600/750/268527 4/0/0/0/587260 4/0/550/750/78024 4/0/600/750/449784 4/1/0/0/628756
4/1/500/750/656086 4/2/0/0/783983 4/2/450/500/489529 4/2/450/750/197853
4/2/500/750/262458 5/0/0/0/521798 5/0/600/750/527050 5/1/0/0/701547 5/1/500/750/660203
5/2/0/0/776654 5/2/500/500/264520 5/2/500/750/572347 5/2/550/750/59926

L30
0/0/0/0/469635 0/0/600/750/65274 0/0/675/750/75766 0/1/0/0/583418 0/1/450/750/326469
0/1/500/750/112153 0/2/0/0/833388 0/2/300/750/190464 0/2/360/750/470799 1/0/0/0/421740
1/0/600/750/75969 1/0/675/750/36336 1/1/0/0/708100 1/1/500/750/355484 1/1/550/750/48035
1/2/0/0/835584 1/2/360/750/24739 1/2/400/750/543285 2/0/0/0/421925 2/0/600/750/90972
2/1/0/0/666915 2/1/600/750/247132 2/2/0/0/911158 2/2/300/750/361254 2/2/360/500/262709
2/2/360/750/7273 3/0/0/0/523376 3/0/675/750/402585 3/1/0/0/633240 3/1/500/750/705751
3/2/0/0/843383 3/2/500/500/303614 3/2/500/750/411016 3/2/550/750/245542 4/0/0/0/437520
4/0/675/750/373321 4/1/0/0/696923 4/1/550/750/164993 4/1/600/750/447531 4/2/0/0/865556
4/2/550/500/346826 4/2/550/750/99511 4/2/600/750/501443 5/0/0/0/415790
5/0/675/750/368233 5/1/0/0/680342 5/1/600/750/551684 5/1/675/750/26509 5/2/0/0/903867
5/2/600/750/238883 5/2/675/750/575975

L31
0/0/0/0/296435 0/1/0/0/826202 0/1/450/750/405 0/1/500/750/406399 0/2/0/0/834040
0/2/450/750/284668 0/2/500/500/128828 0/2/500/750/61421 1/0/0/0/107786 1/1/0/0/769483
1/1/500/500/157776 1/1/500/750/13320 1/1/550/750/274719 1/2/0/0/852207
1/2/400/500/624844 2/0/0/0/360844 2/1/0/0/710773 2/1/450/750/218966 2/1/500/750/262355
2/2/0/0/833386 2/2/360/500/49702 2/2/360/750/426939 2/2/400/500/204078 3/0/0/0/276213
3/1/0/0/820429 3/1/550/750/425952 3/1/600/750/271076 3/2/0/0/903356 3/2/600/750/779692
3/2/675/500/58178 3/2/675/750/56334 4/0/0/0/231441 4/1/0/0/798246 4/1/600/750/209458
4/1/675/750/350138 4/2/0/0/970312 4/2/675/750/832158 5/0/0/0/341435 5/1/0/0/794466
5/1/450/500/302413 5/1/450/750/497302 5/1/500/750/185427 5/2/0/0/864097
5/2/550/750/760179 5/2/600/500/235981 5/2/600/750/3839

L32
0/1/0/0/676021 0/1/500/500/369552 0/1/500/750/161947 0/1/550/500/103309 0/2/0/0/833590
0/2/300/500/478753 0/2/360/500/302255 1/0/0/0/242818 1/1/0/0/668749 1/1/500/750/463780
1/1/550/750/5924 1/2/0/0/860094 1/2/225/500/30280 1/2/300/500/678731 1/2/300/750/62285
2/0/0/0/104529 2/1/0/0/757601 2/1/550/500/29961 2/1/550/750/373840 2/2/0/0/857172
2/2/360/500/302736 2/2/400/500/376167 3/1/0/0/668169 3/1/675/750/355969 3/2/0/0/1046467
3/2/675/750/1000000 4/0/0/0/270745 4/1/0/0/710353 4/1/600/750/639911 4/1/675/750/14288
4/2/0/0/964923 4/2/675/750/1000000 5/0/0/0/107117 5/1/0/0/739162 5/1/675/750/507606
5/2/0/0/988468 5/2/675/750/1000000

L33
0/0/0/0/120660 0/1/0/0/766321 0/1/550/500/48869 0/1/550/750/361994 0/2/0/0/855993
0/2/360/500/176785 0/2/400/500/479627 1/0/0/0/260953 1/1/0/0/668513 1/1/450/750/42461
1/1/500/750/443222 1/2/0/0/856372 1/2/300/500/217473 1/2/300/750/280698
1/2/360/500/214427 2/0/0/0/433739 2/1/0/0/707819 2/1/450/750/242265 2/1/500/750/239558
2/2/0/0/833682 2/2/360/750/376689 2/2/400/500/135641 2/2/400/750/142760 3/0/0/0/222266
3/1/0/0/788036 3/1/600/750/177223 3/1/675/750/321942 3/2/0/0/989697 3/2/675/750/862695
4/0/0/0/287975 4/1/0/0/719917 4/1/600/750/565877 4/1/675/750/21438 4/2/0/0/992106
4/2/600/750/422154 4/2/675/750/577845 5/0/0/0/309321 5/1/0/0/794924 5/1/500/500/712300
5/1/500/750/261784 5/2/0/0/895753 5/2/550/750/680525 5/2/600/750/319474

H0
0/1/0/0/274301 0/1/0/1/692726 0/1/675/750/900071 0/2/0/0/273488 0/2/0/1/759483
0/2/675/750/1000000 1/0/0/1/16478 1/1/0/0/234188 1/1/0/1/590041 1/1/675/750/969916
1/2/0/0/460105 1/2/0/1/699186 1/2/675/750/900994 2/0/0/1/82068 2/1/0/0/440357
2/1/0/1/533347 2/1/675/750/1000000 2/2/0/0/488376 2/2/0/1/455850 2/2/675/750/1000000
3/0/0/1/892594 3/1/0/1/534174 3/2/0/1/573230 3/2/675/750/362751 4/0/0/1/919315
4/1/0/1/512038 4/2/0/1/568646 4/2/675/750/525769 5/0/0/1/802458 5/1/0/1/514939
5/1/675/750/266951 5/2/0/1/682602 5/2/675/750/643676

H1
0/0/0/1/374905 0/0/675/750/277925 0/1/0/1/377761 0/1/675/750/426319 0/2/0/0/497991
0/2/0/1/749340 0/2/675/750/1000000 1/0/0/0/52896 1/0/0/1/482631 1/0/550/500/243284
1/0/600/500/588673 1/1/0/0/21878 1/1/0/1/559414 1/1/550/500/979083 1/1/600/500/20916
1/2/0/0/320413 1/2/0/1/562764 1/2/675/750/1000000 2/0/0/1/138348 2/0/675/750/432760
2/1/0/0/79011 2/1/0/1/609713 2/1/675/750/527902 2/2/0/0/404873 2/2/0/1/768052
2/2/675/750/1000000 3/0/0/1/622123 3/1/0/1/643661 3/2/0/1/564600 3/2/675/750/669607
4/0/0/1/652357 4/1/0/1/581130 4/2/0/0/208143 4/2/0/1/531801 4/2/675/750/165089
5/0/0/1/887286 5/1/0/1/536697 5/2/0/1/573753 5/2/675/750/344174

H2
0/0/0/0/331389 0/0/0/1/386634 0/0/500/500/728061 0/0/550/500/271938 0/1/0/0/279219
0/1/0/1/411131 0/1/500/500/137998 0/1/550/500/862001 0/2/0/0/301742 0/2/0/1/289882
0/2/550/500/328373 0/2/550/750/671626 1/0/0/1/256096 1/0/550/500/1000000 1/1/0/0/235592
1/1/0/1/614162 1/1/550/500/971661 1/1/550/750/28338 1/2/0/0/236870 1/2/0/1/657278
1/2/550/500/59544 1/2/550/750/940455 2/0/0/0/114592 2/0/0/1/445055 2/0/500/500/865692
2/0/550/500/134307 2/1/0/0/120087 2/1/0/1/442431 2/1/500/500/648396 2/1/550/500/351603
2/2/0/0/256419 2/2/0/1/621414 2/2/500/500/125229 2/2/500/750/108451 2/2/550/750/766319
3/0/0/1/499516 3/0/600/500/500760 3/1/0/0/49223 3/1/0/1/452601 3/1/600/500/446908
3/2/0/0/385389 3/2/0/1/613268 3/2/600/750/644572 4/0/0/1/847683 4/1/0/1/571380
4/2/0/1/580936 4/2/675/750/88762 5/0/0/1/646205 5/1/0/1/647961 5/2/0/0/86393
5/2/0/1/554037 5/2/675/750/277231

H3
0/0/0/0/40959 0/0/0/1/501209 0/0/550/500/877279 0/1/0/0/94027 0/1/0/1/471546
0/1/500/500/438285 0/1/550/500/561714 0/2/0/0/307641 0/2/0/1/584615 0/2/675/750/1000000
1/0/0/1/182027 1/0/600/750/482423 1/0/675/750/104266 1/1/0/0/297083 1/1/0/1/591329
1/1/600/500/506663 1/1/600/750/478318 1/2/0/0/279054 1/2/0/1/650504 1/2/675/750/1000000
2/0/0/1/137119 2/0/675/750/468379 2/1/0/0/81463 2/1/0/1/607304 2/1/675/750/544656
2/2/0/0/408396 2/2/0/1/765715 2/2/675/750/1000000 3/0/0/1/635566 3/1/0/1/666008
3/2/0/0/157477 3/2/0/1/540946 3/2/675/750/135291 4/0/0/1/870076 4/1/0/1/550534
4/2/0/1/576619 4/2/675/750/242272 5/0/0/1/890381 5/1/0/1/536007 5/2/0/1/573610
5/2/675/750/349252
\end{verbatim}
}

\section*{Research disclosure}
AI agents using OpenAI Codex developed the proof, searched for exact
certificate data, wrote the verification program and prepared the
manuscript. The finite certificate is part of the proof. A separate
Lean check covers eight scalar lemmas. The geometric argument and the
certificate are outside that formalization. No independent human
verification is claimed.

\end{document}